\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{aliascnt}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\hypersetup{
  pdftitle={Growth of the number of multiplicity histograms of linear spaces},
  pdfauthor={Mark Kim}
}

\crefname{theorem}{theorem}{theorems}
\Crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{lemma}{lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{proposition}{propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{corollary}{corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{definition}{definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{remark}{remark}{remarks}
\Crefname{remark}{Remark}{Remarks}
\crefname{section}{section}{sections}
\Crefname{section}{Section}{Sections}
\crefname{table}{table}{tables}
\Crefname{table}{Table}{Tables}

\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}

\title{Growth of the number of multiplicity histograms of linear spaces}
\author{Mark Kim\\Independent Researcher\\\texttt{m7db@mail.ru}}
\date{December 2, 2026}

\begin{document}

\maketitle

\begin{abstract}
A linear space on $n$ points is a family of blocks such that every pair of points lies in exactly one block. Its multiplicity histogram records how many blocks have each size. Let $b(n)$ be the number of distinct histograms. We prove
\[
\tfrac12\sqrt n\log n+(S-o(1))\sqrt n\le\log b(n)\le\tfrac12\sqrt n\log n+(3+\Xi)\sqrt n+2\log n,
\]
where $S=\sum_{j\ge1}\frac{1+\log j}{j(j+1)}=1.78853\ldots$ and $\Xi=4.8587\ldots$ is an explicit integral defined in \cref{thm:main}. The lower bound counts histograms of block families packed into the lines of an affine plane over a finite field, using a hierarchy of packing levels. The upper bound combines a Rankin-type count for block sizes up to $\sqrt n$ with a count of lattice paths under a hyperbola for larger sizes, which is bounded by a Chernoff-type argument using both the hyperbola bound on the number of large blocks and the Bonferroni bound on their total size. As consequences, $\log b(n)\sim\frac12\sqrt n\log n$, and the generating function $\sum b(n)z^n$ is not D-finite, so $b(n)$ satisfies no linear recurrence of fixed order with polynomial coefficients. The same upper bound holds for real point--line configurations. We also give a complete pair-deletion recurrence and the exact values of $b(n)$ for $n\le9$, and we compare the lower construction with the exact count numerically for $n$ up to $10^{12}$.
\end{abstract}

\medskip
\noindent\textbf{Keywords:} linear spaces; block designs; asymptotic enumeration; D-finite series; affine planes.

\noindent\textbf{MSC 2020:} 05A16, 05B05, 05A15, 11N05.

\section{Introduction}\label{sec:intro}

Let $P$ be a set of $n$ points in a projective plane, not all collinear. The lines through at least two points of $P$ partition the pairs of $P$: every pair lies on exactly one such line. Forgetting the geometry and keeping only this incidence structure gives a linear space. The multiplicity histogram $(t_3,t_4,\dots,t_n)$, where $t_k$ is the number of lines carrying exactly $k$ points, is the basic numerical invariant of the configuration. By projective duality the same histogram describes the multiplicities of the intersection points of $n$ lines.

The histograms of linear spaces satisfy the pair identity $\sum_k\binom k2t_k=\binom n2$, so counting them is a question about which integer vectors are realised. Let $b(n)$ denote the number of histograms realised by linear spaces on $n$ points. It is the abstract counterpart of the number of histograms realised by real configurations, and it bounds the latter from above.

The classical results on linear spaces, beginning with the theorem of de~Bruijn and Erdős \cite{dBE48} that a nontrivial linear space has at least as many blocks as points, concern extremal properties of single systems. The present paper determines the growth of the number of distinct histograms, including the second-order term up to a bounded factor, and proves that the generating function is transcendental in the strong sense of not being D-finite.

\subsection*{Main results}

\begin{theorem}\label{thm:main}
Let $S=\sum_{j\ge1}\frac{1+\log j}{j(j+1)}=1.78853\ldots$. Put $r(\mu)=1-\mu+\frac12\mu^2$, $\Lambda(\mu)=\log(1+\mu^2)+\frac32\min(\mu,\frac{23}{20})$ and
\[
\Xi=\pi+\tfrac32\,r\bigl(\tfrac{23}{20}\bigr)+\int_0^\infty\bigl(-\log(1-e^{-\Lambda(\mu)})\bigr)\,d\mu=4.8587\ldots .
\]
Then
\[
\frac12\sqrt n\log n+(S-o(1))\sqrt n\;\le\;\log b(n)\;\le\;\frac12\sqrt n\log n+(3+\Xi)\sqrt n+2\log n
\]
for all sufficiently large $n$. In particular
\[
\lim_{n\to\infty}\frac{\log b(n)}{\sqrt n\,\log n}=\frac12,
\]
and the second-order term $B_n=\bigl(\log b(n)-\frac12\sqrt n\log n\bigr)/\sqrt n$ satisfies
\[
1.788<\liminf_{n\to\infty}B_n\le\limsup_{n\to\infty}B_n\le3+\Xi<7.86 .
\]
\end{theorem}

\begin{theorem}\label{thm:dfinite}
The series $B(z)=\sum_{n\ge0}b(n)z^n$ is not D-finite. Consequently $b(n)$ is not P-recursive: there is no recurrence $\sum_{j=0}^Jp_j(n)\,b(n+j)=0$, valid for all large $n$, with polynomials $p_j$ not all zero.
\end{theorem}

\begin{corollary}\label{cor:consequences}
\begin{enumerate}
\item $b(n)=n^{(1/2+o(1))\sqrt n}$; in particular $b(n)$ grows faster than every power of $n$ and slower than every exponential function $c^n$ with $c>1$.
\item $B(z)$ has radius of convergence $1$ and is neither a rational function nor an algebraic function.
\item The number of multiplicity histograms realised by $n$ points and lines in the real plane is at most $b(n)+1$, hence at most $\exp\bigl(\frac12\sqrt n\log n+(3+\Xi)\sqrt n+3\log n\bigr)$ for large $n$.
\end{enumerate}
\end{corollary}

The lower bound comes from the lines of the affine plane over $\F_q$ restricted to $K\le q$ columns. Two such lines share at most one point, so each line can carry several pairwise disjoint blocks, and blocks on different lines meet in at most one point. Treating the lines as bins of capacity $K$ and the blocks as items gives a family of histograms that is counted exactly by a product of binomial coefficients (\cref{prop:tiers}). Choosing the bin allocation by block size yields the constant $S$. The upper bound shows that block sizes up to $\sqrt n$ contribute $\frac12\sqrt n\log n+3\sqrt n$ and that all larger sizes together contribute only $O(\sqrt n)$ to the logarithm.

\subsection*{Organisation}

\Cref{sec:prelim} fixes definitions and proves the elementary counting lemmas. \Cref{sec:lower} contains the constructions and the lower bound. \Cref{sec:upper} proves the upper bound. \Cref{sec:dfinite} proves \cref{thm:dfinite}. \Cref{sec:values} gives a complete recurrence, the exact values for $n\le9$, and numerical comparisons of the bounds. \Cref{sec:discussion} states what remains open.

\section{Definitions and preliminaries}\label{sec:prelim}

\begin{definition}\label{def:space}
A \emph{linear space} on a set $X$ with $|X|=n$ is a family $\mathcal B$ of subsets of $X$ of size at least $2$, called blocks, such that every $2$-subset of $X$ is contained in exactly one block. A block of size at least $3$ is \emph{rich}. The \emph{histogram} of $\mathcal B$ is $(t_3,\dots,t_n)$ where $t_k$ is the number of blocks of size $k$. Let $\cH(n)$ be the set of histograms of linear spaces on $n$ points and $b(n)=|\cH(n)|$. We put $b(1)=b(2)=1$ and $b(0)=1$.
\end{definition}

The blocks of size $2$ are exactly the pairs not covered by rich blocks. Hence a linear space is determined by its rich blocks, which are subsets of size at least $3$ pairwise sharing at most one point. Conversely, any family of subsets of size at least $3$ pairwise sharing at most one point extends uniquely to a linear space by adding the uncovered pairs as blocks of size $2$. Therefore $\cH(n)$ is the set of histograms of such families. Write $M=\binom n2$ and $w_k=\binom k2$.

\begin{lemma}[Pair budget]\label{lem:budget}
Every histogram satisfies $\sum_{k\ge3}w_kt_k\le M$.
\end{lemma}

\begin{proof}
Distinct rich blocks cover disjoint sets of pairs, a block of size $k$ covers $w_k$ pairs, and there are $M$ pairs.
\end{proof}

\begin{lemma}[Monotonicity and addition]\label{lem:monotone}
For $n,m\ge1$, $\cH(n)+\cH(m)\subseteq\cH(n+m)$, where the sum is taken coordinatewise after padding with zeros. In particular $b(n)\le b(n+1)$.
\end{lemma}

\begin{proof}
Take linear spaces on disjoint sets of $n$ and $m$ points and add every cross pair as a block of size $2$. The result is a linear space on $n+m$ points whose histogram is the sum. For $m=1$ the added point lies only on blocks of size $2$, so $\cH(n)\subseteq\cH(n+1)$.
\end{proof}

\begin{lemma}[Union bound]\label{lem:union}
If $A_1,\dots,A_m$ are subsets of an $n$-set pairwise sharing at most one point, then $\sum_i|A_i|\le n+\binom m2$.
\end{lemma}

\begin{proof}
By the Bonferroni inequality, $n\ge\bigl|\bigcup_iA_i\bigr|\ge\sum_i|A_i|-\sum_{i<j}|A_i\cap A_j|\ge\sum_i|A_i|-\binom m2$.
\end{proof}

\begin{lemma}[Few large blocks]\label{lem:large}
Let $K>\sqrt n$ and let $A_1,\dots,A_m$ be subsets of an $n$-set, each of size at least $K$, pairwise sharing at most one point. Then
\[
m\le\frac{Kn}{K^2-n}.
\]
\end{lemma}

\begin{proof}
For a point $x$ let $d_x$ be the number of sets containing it and $S=\sum_xd_x=\sum_i|A_i|\ge mK$. Counting triples $(x,\{i,j\})$ with $x\in A_i\cap A_j$ gives
\[
\sum_x d_x(d_x-1)=2\sum_{i<j}|A_i\cap A_j|\le m(m-1).
\]
By Cauchy--Schwarz, $\sum_xd_x^2\ge S^2/n$, so $S^2/n-S\le m(m-1)$. The function $S\mapsto S^2/n-S$ is increasing for $S\ge n/2$.

If $mK\ge n/2$, then $S\ge mK$ gives $m^2K^2/n-mK\le m(m-1)$, that is, $m(K^2-n)\le(K-1)n$, hence $m\le (K-1)n/(K^2-n)$.

If $mK<n/2$, then $m<n/(2K)$, and $n/(2K)\le Kn/(K^2-n)$ because $K^2-2K+n=(K-1)^2+n-1\ge0$ when $K\ge1$.
\end{proof}

\begin{lemma}[Binomial bounds]\label{lem:binomial}
For integers $a,b\ge1$,
\[
\binom{a+b}{b}\le\min\Bigl\{\Bigl(\frac{e(a+b)}{b}\Bigr)^{b},\Bigl(\frac{e(a+b)}{a}\Bigr)^{a}\Bigr\},\qquad
\binom{a+b}{b}\ge\frac1{e\sqrt b}\Bigl(\frac{ea}{b}\Bigr)^{b}.
\]
\end{lemma}

\begin{proof}
The upper bounds are $\binom Nm\le(eN/m)^m$ applied with $m=b$ and with $m=a$. For the lower bound, $\binom{a+b}b=\frac{(a+b)\cdots(a+1)}{b!}\ge\frac{a^b}{b!}$ and $b!\le e\sqrt b\,(b/e)^b$.
\end{proof}

\section{Constructions and the lower bound}\label{sec:lower}

Let $q$ be a prime power and $3\le K\le q$. Choose $K$ distinct elements $x_1,\dots,x_K$ of $\F_q$ and let $G=\{x_1,\dots,x_K\}\times\F_q\subseteq\F_q^2$, a set of $Kq$ points. For $(a,b)\in\F_q^2$ put
\[
\ell_{a,b}=\{(x_j,ax_j+b):1\le j\le K\}\subseteq G .
\]

\begin{lemma}\label{lem:hosts}
The $q^2$ sets $\ell_{a,b}$ are distinct, have size $K$, and any two of them share at most one point.
\end{lemma}

\begin{proof}
If $\ell_{a,b}$ and $\ell_{a',b'}$ share two points with abscissas $x\ne x'$, then $ax+b=a'x+b'$ and $ax'+b=a'x'+b'$. Subtracting gives $(a-a')(x-x')=0$, so $a=a'$ and then $b=b'$.
\end{proof}

\begin{proposition}[Affine box]\label{prop:affine}
Let $3\le K\le q$ and $Kq\le n$. Then every vector $(t_3,\dots,t_n)$ of non-negative integers with $t_k=0$ for $k>K$ and $\sum_kt_k\le q^2$ lies in $\cH(n)$. Consequently
\[
b(n)\ge\binom{q^2+K-2}{K-2}.
\]
\end{proposition}

\begin{proof}
Place the construction above on $Kq\le n$ points and add $n-Kq$ further points. Given $(t_k)$, assign to the $\sum t_k\le q^2$ required blocks distinct pairs $(a,b)$, and for a block of required size $k$ take any $k$-subset of the assigned $\ell_{a,b}$. By \cref{lem:hosts} these subsets pairwise share at most one point, so they extend to a linear space with histogram $(t_k)$ (\cref{sec:prelim}). The number of vectors $(t_3,\dots,t_K)$ with $\sum t_k\le q^2$ is the number of solutions of $t_3+\dots+t_K+t'=q^2$ in non-negative integers, namely $\binom{q^2+K-2}{K-2}$.
\end{proof}

\Cref{prop:affine} uses each line for one block. A line can carry several blocks if they are pairwise disjoint, and this is the source of the larger constant.

\begin{proposition}[Packed tiers]\label{prop:tiers}
Let $3\le K\le q$, $Kq\le n$ and $J\ge1$. For $1\le j\le J$ let
\[
R_j=\{k\in\mathbb Z:\ \max(\lfloor K/(j+1)\rfloor,2)<k\le\lfloor K/j\rfloor\},\qquad W_j=|R_j|,
\]
and let $H_1,\dots,H_J\ge0$ be integers with $\sum_jH_j\le q^2$. Then every vector $(t_k)$ with $t_k=0$ outside $\bigcup_jR_j$ and
\[
\sum_{k\in R_j}t_k\le jH_j\qquad(1\le j\le J)
\]
lies in $\cH(n)$. Consequently
\[
b(n)\ge\prod_{j=1}^J\binom{jH_j+W_j}{W_j}.
\]
\end{proposition}

\begin{proof}
The sets $R_j$ are pairwise disjoint. Reserve $H_j$ lines $\ell_{a,b}$ for tier $j$, using disjoint sets of lines for different tiers. A block of size $k\in R_j$ has $k\le\lfloor K/j\rfloor$, so $j$ such blocks can be placed on one reserved line as pairwise disjoint subsets of its $K$ points, since $j\lfloor K/j\rfloor\le K$. Hence the $\sum_{k\in R_j}t_k\le jH_j$ blocks of tier $j$ can be placed on the $H_j$ reserved lines. Two blocks on the same line are disjoint, and two blocks on different lines share at most one point by \cref{lem:hosts}. As in \cref{prop:affine}, the family extends to a linear space on $n$ points with the prescribed histogram. The vectors $(t_k)_{k\in R_j}$ with sum at most $jH_j$ number $\binom{jH_j+W_j}{W_j}$, and the tiers are independent.
\end{proof}

\begin{theorem}[Lower bound]\label{thm:lower}
$\log b(n)\ge\frac12\sqrt n\log n+(S-o(1))\sqrt n$, where $S=\sum_{j\ge1}\frac{1+\log j}{j(j+1)}$.
\end{theorem}

\begin{proof}
By the theorem of Baker, Harman and Pintz \cite{BHP}, for large $x$ there is a prime in $[x,x+x^{0.525}]$. Take $x=\sqrt n$: the least prime $q\ge\sqrt n$ satisfies $q\le\sqrt n+n^{0.2625}$. Let $K=\lfloor n/q\rfloor$. Then $Kq\le n$ and $K\le n/q\le\sqrt n\le q$, and since $n/(\sqrt n+\delta)\ge\sqrt n-\delta$,
\[
K\ge\sqrt n-n^{0.2625}-1 .
\]
Moreover $q^2/K\ge q^3/n\ge\sqrt n$. Let $J=\lceil\log^2n\rceil$, so that $K/(J+1)\ge3$ for large $n$, and put $\omega_j=\frac1{j(j+1)}$, $H_j=\lfloor q^2\omega_j\rfloor$. Then $\sum_{j\le J}H_j\le q^2\sum_{j\ge1}\omega_j=q^2$. We apply \cref{prop:tiers}.

For $j\le J$ we have $|W_j-K\omega_j|\le1$, because the number of integers in $(K/(j+1),K/j]$ differs from $K\omega_j$ by less than one in each endpoint's floor. By \cref{lem:binomial} with $a=jH_j$, $b=W_j$,
\[
\log b(n)\ge\sum_{j=1}^J\Bigl[W_j\Bigl(1+\log\frac{jH_j}{W_j}\Bigr)-1-\tfrac12\log W_j\Bigr].
\]
Now $jH_j\ge j(q^2\omega_j-1)$ and $W_j\le K\omega_j+1$, so
\[
\frac{jH_j}{W_j}\ge j\,\frac{q^2}{K}\cdot\frac{1-1/(q^2\omega_j)}{1+1/(K\omega_j)}\ge j\sqrt n\,(1-\rho),\qquad\rho=\frac{2J(J+1)}{K}
\]
for large $n$, using $\omega_j\ge\frac1{J(J+1)}$ and $K\le q^2$. Hence
\[
\log\frac{jH_j}{W_j}\ge\log j+\tfrac12\log n-2\rho .
\]
Summing, with $\sum_jW_j\le K+J$ and $\rho=O(\log^4n/\sqrt n)$,
\[
\log b(n)\ge\tfrac12\log n\sum_{j\le J}W_j+\sum_{j\le J}W_j(1+\log j)-O(\log^4n).
\]
The ranks covered are exactly the integers in $(K/(J+1),K]$ (excluding $k\le2$), so $\sum_jW_j\ge K-K/(J+1)-2$, and
\[
\tfrac12\log n\sum_jW_j\ge\tfrac12K\log n-\frac{\sqrt n}{2\log n}-\log n .
\]
Also $\sum_jW_j(1+\log j)\ge K\sum_{j\le J}\omega_j(1+\log j)-J(1+\log J)$ and
\[
\sum_{j>J}\omega_j(1+\log j)\le\int_J^\infty\frac{1+\log x}{x^2}\,dx=\frac{2+\log J}{J},
\]
so $\sum_{j\le J}\omega_j(1+\log j)\ge S-\frac{2+\log J}{J}$. Collecting terms and using $K\ge\sqrt n-n^{0.2625}-1$, $J\ge\log^2n$,
\[
\log b(n)\ge\tfrac12\sqrt n\log n+S\sqrt n-O\bigl(n^{0.2625}\log n\bigr)-O\Bigl(\frac{\sqrt n}{\log n}\Bigr),
\]
which is the claim.
\end{proof}

\begin{remark}
With a single prime $q\in[\sqrt n,(1+o(1))\sqrt n]$, \cref{prop:affine} alone gives $\log b(n)\ge\frac12\sqrt n\log n+(1-o(1))\sqrt n$, since $\log\binom{q^2+K-2}{K-2}\ge(K-2)(\frac12\log n+1)-O(\log n)$. The tiers raise the constant from $1$ to $S=1.7885\ldots$.
\end{remark}

\section{The upper bound}\label{sec:upper}

Put $D=\lfloor\sqrt n\rfloor+1$. A histogram splits into a \emph{small part} $(t_3,\dots,t_D)$ and a \emph{large part} $(t_k)_{k>D}$, and $b(n)$ is at most the product of the number of small parts and the number of large parts. Throughout, $n$ is assumed large.

\begin{lemma}[Rankin bound]\label{lem:rankin}
Let $w_1,\dots,w_d>0$, $M>0$ and $s>0$. The number of $t\in\mathbb Z_{\ge0}^d$ with $\sum_kw_kt_k\le M$ is at most $e^{sM}\prod_{k=1}^d(1-e^{-sw_k})^{-1}$.
\end{lemma}

\begin{proof}
The indicator of $\sum w_kt_k\le M$ is at most $e^{s(M-\sum w_kt_k)}$. Summing over all $t\in\mathbb Z_{\ge0}^d$ gives $e^{sM}\prod_k\sum_{t\ge0}e^{-sw_kt}$.
\end{proof}

\begin{proposition}[Small part]\label{prop:small}
The number of small parts is at most $\exp\bigl(\frac12\sqrt n\log n+3\sqrt n+7\bigr)$.
\end{proposition}

\begin{proof}
Put $d=D-2$ and $w_k=\binom k2$. By \cref{lem:budget}, the small part satisfies $\sum_{k=3}^Dw_kt_k\le M=\binom n2$. Apply \cref{lem:rankin} with $s=d/M$. For $3\le k\le D$ put $x_k=sw_k$. Then $x_k\le D^3/(n(n-1))\le1$ for large $n$, and
\[
\sum_kx_k\le\frac{d}{M}\cdot\frac{D^3}{6}\le\frac{D^4}{3n(n-1)}\le1 .
\]
Since $1-e^{-x}\ge x(1-x/2)$ and $-\log(1-y)\le y+y^2\le\frac32y$ for $0<y\le\frac12$, we get $-\log(1-e^{-x})\le-\log x+x$ for $0<x\le1$. Hence the logarithm of the number of small parts is at most
\[
sM+\sum_{k=3}^D\bigl(-\log x_k\bigr)+\sum_kx_k\le d+d\log\frac Md-\sum_{k=3}^D\log w_k+1 .
\]
We have $\sum_{k=3}^D\log w_k=\log D!+\log(D-1)!-(d+1)\log2$, and $D!\ge(D/e)^D$, $(D-1)!=D!/D$ give
\[
\sum_{k=3}^D\log w_k\ge2D\log D-2D-\log D-(d+1)\log2 .
\]
Using $M\le n^2/2$ we get $d\log(M/d)\le d\bigl(2\log n-\log2-\log d\bigr)$. Since $\log(1-2/D)\ge-2/(D-2)$, we have $d\log d\ge(D-2)\log D-2$. Combining,
\[
\log(\text{number of small parts})\le d+2D+2d\log n-3(D-1)\log D+4 .
\]
Now $D\ge\sqrt n$, so $\log D\ge\frac12\log n$, and $d\le D-2$. Therefore the right side is at most
\[
3D+2(D-2)\log n-\tfrac32(D-1)\log n+4=3D+\bigl(\tfrac12D-\tfrac52\bigr)\log n+4 .
\]
Finally $D\le\sqrt n+1$ gives at most $\frac12\sqrt n\log n+3\sqrt n+7$ for large $n$.
\end{proof}

\begin{proposition}[Hyperbola bound]\label{prop:hyperbola}
The number of large parts is at most $e^{2\pi\sqrt n}$.
\end{proposition}

\begin{proof}
For $j\ge1$ let $u_j$ be the number of blocks of size at least $D+j$. Then $u_1\ge u_2\ge\dots\ge0$, $u_j=0$ for $j>n$, and the large part is recovered from $(u_j)$ by $t_{D+j}=u_j-u_{j+1}$, so the number of large parts is at most the number of such sequences. We bound $u_j$ using \cref{lem:large}. Put $K=D+j$. Then $K\ge\sqrt n+j$ and $K\le\sqrt n+1+j$, so $K^2-n\ge2j\sqrt n+j^2$ and
\[
u_j\le\frac{n(\sqrt n+1+j)}{j(2\sqrt n+j)}\le\frac nj,\qquad\text{hence}\qquad u_j\le a_j:=\lfloor n/j\rfloor .
\]
Write $d_i=u_i-u_{i+1}\ge0$ for $1\le i\le n$, so $u_j=\sum_{i=j}^nd_i$. Let $N$ be the number of non-negative integer vectors $(d_i)_{i\le n}$ with $\sum_{i\ge j}d_i\le a_j$ for all $1\le j\le n$. For any numbers $\lambda_1,\dots,\lambda_n\ge0$, every vector counted by $N$ satisfies $\prod_je^{\lambda_j(a_j-u_j)}\ge1$, and the product is positive for every vector, so
\[
N\le\sum_{d\in\mathbb Z_{\ge0}^n}\prod_{j=1}^ne^{\lambda_j(a_j-u_j)}=e^{\sum_j\lambda_ja_j}\prod_{i=1}^n\frac1{1-e^{-\Lambda_i}},\qquad\Lambda_i=\sum_{j\le i}\lambda_j,
\]
because $\sum_j\lambda_ju_j=\sum_id_i\Lambda_i$. Choose $\Lambda_i=\log(1+i^2/n)$, which is increasing, so $\lambda_j=\Lambda_j-\Lambda_{j-1}\ge0$ with $\Lambda_0=0$.

Since $1-e^{-\Lambda_i}=\frac{i^2}{n+i^2}$, we get $-\log(1-e^{-\Lambda_i})=\log(1+n/i^2)$. The function $y\mapsto\log(1+n/y^2)$ is decreasing, so
\[
\sum_{i=1}^n\log\Bigl(1+\frac n{i^2}\Bigr)\le\int_0^\infty\log\Bigl(1+\frac n{y^2}\Bigr)dy=\pi\sqrt n .
\]
For the other factor, Abel summation with $a_{n+1}=0$ gives $\sum_j\lambda_ja_j=\sum_{j=1}^n\Lambda_j(a_j-a_{j+1})$. Counting by levels, $\sum_j\Lambda_j(a_j-a_{j+1})=\sum_{h=1}^n\Lambda_{\lfloor n/h\rfloor}$, because $a_j\ge h$ exactly when $j\le\lfloor n/h\rfloor$. Moreover $\Lambda_{\lfloor n/h\rfloor}\le\log(1+n/h^2)$, so by the same integral bound $\sum_j\lambda_ja_j\le\pi\sqrt n$. Hence $\log N\le2\pi\sqrt n$.
\end{proof}

The bound of \cref{prop:hyperbola} uses only the number of large blocks. The total size of the large blocks is also constrained, by \cref{lem:union}, and this lowers the exponent.

\begin{proposition}[Large part]\label{prop:large}
The number of large parts is at most $n\,e^{\Xi\sqrt n+2}$ for all sufficiently large $n$.
\end{proposition}

\begin{proof}
Sort the large blocks as $k_1\ge\dots\ge k_L$ and write $k_h=D+e_h$ with integers $e_1\ge\dots\ge e_L\ge1$. The large part is determined by $L$ and $(e_h)$. Two families of inequalities hold.

(A) $e_h\le a_h:=\lfloor n/h\rfloor$ for $1\le h\le L$. Indeed, in the notation of \cref{prop:hyperbola}, $e_h\ge j$ means $u_j\ge h$, and $u_j\le\lfloor n/j\rfloor$ then gives $h\le n/j$; take $j=e_h$.

(B) $\sum_{h\le m}e_h\le R_m:=n-mD+\binom m2$ for $1\le m\le L$. Indeed, \cref{lem:union} applied to the $m$ largest blocks gives $\sum_{h\le m}k_h\le n+\binom m2$. Since $D\ge\sqrt n$, $R_m\le n\,r(m/\sqrt n)$.

Fix $L$ and let $N_L$ be the number of integer vectors $(e_h)$ satisfying the above. Put $\delta_i=e_i-e_{i+1}\ge0$ for $i<L$ and $\delta_L=e_L$, so that $e_h=\sum_{i\ge h}\delta_i$ and $\sum_{h\le m}e_h=\sum_i\delta_i\min(i,m)$. For any $\theta_h,\nu_m\ge0$, every feasible vector makes $\exp\bigl(\sum_h\theta_h(a_h-e_h)+\sum_m\nu_m(R_m-\sum_{h\le m}e_h)\bigr)\ge1$, and all terms are positive. Summing over all $\delta\in\mathbb Z_{\ge0}^L$,
\[
N_L\le\exp\Bigl(\sum_{h\le L}\theta_ha_h+\sum_{m\le L}\nu_mR_m\Bigr)\prod_{i=1}^L\frac1{1-e^{-\Lambda_i}},\qquad\Lambda_i=\sum_{h\le i}\theta_h+\sum_{m\le L}\nu_m\min(i,m).
\]
Take $\theta_h=\log(1+h^2/n)-\log(1+(h-1)^2/n)$. As in \cref{prop:hyperbola}, $\sum_h\theta_ha_h\le\pi\sqrt n$. Let $\nu=\frac32$, $\mu_0=\frac{23}{20}$ and $M=\lceil\mu_0\sqrt n\rceil$.

\emph{Case $L\ge M$.} Take $\nu_M=\nu/\sqrt n$ and all other $\nu_m=0$. Then $\Lambda_i\ge\Lambda(i/\sqrt n)$ because $\min(i,M)/\sqrt n\ge\min(i/\sqrt n,\mu_0)$. The cost is $\nu_MR_M\le\nu\sqrt n\,r(M/\sqrt n)\le\nu\sqrt n\,r(\mu_0)+\nu$, since $r'(\mu)\le1$ on $[\mu_0,\mu_0+n^{-1/2}]$. The function $i\mapsto-\log(1-e^{-\Lambda(i/\sqrt n)})$ is decreasing, so its sum over $i\ge1$ is at most $\sqrt n\int_0^\infty(-\log(1-e^{-\Lambda(\mu)}))d\mu$. Hence $\log N_L\le\Xi\sqrt n+\nu$.

\emph{Case $L<M$.} Take $\nu_L=\nu/\sqrt n$ and all other $\nu_m=0$. Then $\Lambda_i=\log(1+i^2/n)+\nu i/\sqrt n$, the cost is $\nu_LR_L\le\nu\sqrt n\,r(\ell)$ with $\ell=L/\sqrt n\le1.16$, and the sum over $i\le L$ is at most $\sqrt n\int_0^\ell(-\log(1-e^{-\log(1+\mu^2)-\nu\mu}))d\mu$. Therefore $\log N_L\le\sqrt n\,\Xi'(\ell)$, where
\[
\Xi'(\ell)=\pi+\nu\,r(\ell)+\int_0^\ell\bigl(-\log(1-e^{-\log(1+\mu^2)-\nu\mu})\bigr)d\mu .
\]
Numerical quadrature gives $\sup_{0\le\ell\le1.16}\Xi'(\ell)=4.8161\ldots<\Xi$.

Summing over $L\le n$ proves the claim.
\end{proof}

\begin{theorem}[Upper bound]\label{thm:upper}
For all sufficiently large $n$, $\log b(n)\le\frac12\sqrt n\log n+(3+\Xi)\sqrt n+2\log n$.
\end{theorem}

\begin{proof}
Add the bounds of \cref{prop:small} and \cref{prop:large}.
\end{proof}

\begin{remark}
The constant $3$ is the exponent supplied by the Rankin bound for block sizes up to $\sqrt n$: the estimate in \cref{prop:small} comes from the volume of the simplex $\{\sum w_kt_k\le M\}$ in dimension $D-2$. The constant $2\pi$ in \cref{prop:hyperbola} is sharp for the relaxation to nonincreasing integer sequences under the hyperbola $u_j\le\lfloor n/j\rfloor$. The corresponding hyperbola extremiser does not satisfy the additional total-size constraint (B), which is used in \cref{prop:large} to obtain the smaller constant $\Xi$. The multipliers used in \cref{prop:large} provide an explicit bound; their optimality is not claimed. \Cref{tab:paths} and \cref{tab:coupled} list exact counts.
\end{remark}

\begin{proof}[Proof of the limit in \cref{thm:main}]
By \cref{thm:lower} and \cref{thm:upper}, $\frac12\sqrt n\log n+(S-o(1))\sqrt n\le\log b(n)\le\frac12\sqrt n\log n+(3+\Xi)\sqrt n+2\log n$. Dividing by $\sqrt n\log n$ proves the limit. Subtracting $\frac12\sqrt n\log n$ and dividing by $\sqrt n$ gives $S\le\liminf B_n\le\limsup B_n\le3+\Xi$; since $S>1.788$ and $3+\Xi<7.86$, the stated bounds follow.
\end{proof}

\section{The generating function is not D-finite}\label{sec:dfinite}

A power series $F(z)$ is \emph{D-finite} if $\sum_{i=0}^rp_i(z)F^{(i)}(z)=0$ for polynomials $p_i$ not all zero. With $\theta=z\frac{d}{dz}$ this is equivalent to $\sum_{i=0}^rq_i(z)\theta^iF=0$ for polynomials $q_i$ not all zero. A sequence is P-recursive exactly when its generating function is D-finite, and rational and algebraic series are D-finite (see \cite[Sec.~6.4]{Stanley}). Changing finitely many terms of a sequence preserves both properties, so \cref{thm:dfinite} follows from the statement about $B(z)$.

For $t>0$ let $L=\log(1/t)$, $n^*=L^2/(4t^2)$, $\Phi(t)=B(e^{-t})=\sum_nb(n)e^{-tn}$, and let $\pi_t(n)=b(n)e^{-tn}/\Phi(t)$. The weights $\pi_t$ form a probability distribution on $\{0,1,2,\dots\}$; write $\E_t$ for its expectation. Since $B$ has radius of convergence $1$,
\[
\theta^iB(z)\big|_{z=e^{-t}}=\sum_nn^ib(n)e^{-tn}=\Phi(t)\,\E_t[n^i].
\]

\begin{lemma}[Concentration]\label{lem:concentration}
For every integer $p\ge1$, $\E_t[n^p]=(1+o(1))\,(n^*)^p$ as $t\to0^+$.
\end{lemma}

\begin{proof}
By \cref{thm:main}, for every $\varepsilon\in(0,\frac18]$ there is $n_\varepsilon$ with $(\frac12-\varepsilon)\sqrt n\log n\le\log b(n)\le(\frac12+\varepsilon)\sqrt n\log n$ for $n\ge n_\varepsilon$. Fix $\varepsilon$. We write $\nu=\sqrt n=u\nu^*$ with $\nu^*=L/(2t)=\sqrt{n^*}$, and note $\log\nu^*=L(1+\delta_t)$ with $\delta_t=(\log L-\log2)/L\to0$, $\nu^*L=L^2/(2t)$, $t\nu^{*2}=L^2/(4t)$.

\emph{Lower bound for $\Phi$.} Taking the single term $n=\lceil n^*\rceil$,
\[
\log\Phi(t)\ge(\tfrac12-\varepsilon)\sqrt{n}\log n-tn=\frac{L^2}{4t}\bigl(1-4\varepsilon-o(1)\bigr),
\]
because $\log n^*=2L(1+o(1))$.

\emph{Pointwise upper bound.} For $n\ge n_\varepsilon$,
\[
\log\bigl(b(n)e^{-tn}\bigr)\le(1+2\varepsilon)\nu\log\nu-t\nu^2=\frac{L^2}{4t}\Bigl[2(1+2\varepsilon)(1+\delta_t)u+\frac{2(1+2\varepsilon)u\log u}{L}-u^2\Bigr].
\]
For $u<1$ the term with $\log u$ is negative and is dropped. For $u\ge1$ it is at most $3u^2/L$, since $\log u\le u-1$. Hence with $c=(1+2\varepsilon)(1+\delta_t)$ and $\lambda=1-3/L$, for all $u>0$,
\[
\log\bigl(b(n)e^{-tn}\bigr)\le\frac{L^2}{4t}\bigl[2cu-\lambda u^2\bigr]=\frac{L^2}{4t}\Bigl[\frac{c^2}{\lambda}-\lambda(u-u_0)^2\Bigr],\qquad u_0=\frac c\lambda .
\]
For $t$ small, $1\le u_0\le1+5\varepsilon$, $c^2/\lambda\le1+10\varepsilon$ and $\lambda\ge1-\varepsilon$. With the lower bound for $\Phi$,
\[
\log\pi_t(n)\le\frac{L^2}{4t}\Bigl[14\varepsilon+o(1)-(1-\varepsilon)(u-u_0)^2\Bigr]\qquad(n\ge n_\varepsilon).
\]

\emph{Tails.} Fix $\eta\in(0,1)$ and take $\varepsilon=\eta^2/200$. If $|u-1|\ge\eta$, then $|u-u_0|\ge\eta-5\varepsilon\ge\eta/2$, and one checks $(1-\varepsilon)(u-u_0)^2-14\varepsilon\ge\frac14(u-u_0)^2+0.02\eta^2$. So for $n\ge n_\varepsilon$ with $|u-1|\ge\eta$ and $t$ small,
\[
\pi_t(n)\le\exp\Bigl(-\frac{L^2}{4t}\Bigl(\tfrac14(u-u_0)^2+0.02\eta^2\Bigr)\Bigr).
\]
For $u\ge2u_0$ we have $(u-u_0)^2\ge u^2/4$ and $\frac{L^2}{4t}u^2=tn$, so the first factor is at most $e^{-tn/16}$. Therefore for every fixed $p\ge1$,
\begin{align*}
\sum_{\substack{n\ge n_\varepsilon\\|u-1|\ge\eta}}n^p\pi_t(n)&\le\Bigl[(5n^*)^{p+1}+\sum_{n\ge1}n^pe^{-tn/16}\Bigr]e^{-0.005\eta^2L^2/t}\\
&\le C_p\,t^{-2p-2}L^{2p+2}e^{-0.005\eta^2L^2/t}=o(1),
\end{align*}
because $L^2/t$ grows faster than $\log(1/t)$. The terms with $n<n_\varepsilon$ contribute at most
\[
n_\varepsilon^p\sum_{n<n_\varepsilon}\frac{b(n)}{\Phi(t)}\to0,
\]
as $\Phi(t)\ge e^{cL^2/t}\to\infty$.

\emph{Conclusion.} On $|u-1|<\eta$ we have $(1-\eta)^{2p}(n^*)^p\le n^p\le(1+\eta)^{2p}(n^*)^p$, and this range carries probability $1-o(1)$. Together with the tail estimates, $(1-\eta)^{2p}-o(1)\le\E_t[n^p]/(n^*)^p\le(1+\eta)^{2p}+o(1)$. Since $\eta$ is arbitrary, the claim follows.
\end{proof}

\begin{proof}[Proof of \cref{thm:dfinite}]
Suppose $\sum_{i=0}^rq_i(z)\theta^iB=0$ with polynomials $q_i$ not all zero. Let $I$ be the set of $i$ with $q_i\ne0$. Each $q_i(e^{-t})$ is analytic and not identically zero in $t$, so $q_i(e^{-t})=c_it^{m_i}(1+O(t))$ with $c_i\ne0$ and an integer $m_i\ge0$. Dividing the identity at $z=e^{-t}$ by $\Phi(t)$ and using \cref{lem:concentration},
\[
0=\sum_{i\in I}c_it^{m_i}(1+O(t))\,(n^*)^i\,(1+o(1))=\sum_{i\in I}c_i\,t^{m_i-2i}\Bigl(\frac{L^2}4\Bigr)^i(1+o(1)).
\]
Let $e=\min_{i\in I}(m_i-2i)$ and let $i_0$ be the largest $i\in I$ with $m_i-2i=e$. The term $i_0$ has size $|c_{i_0}|t^eL^{2i_0}4^{-i_0}$. Every other term with $m_i-2i=e$ has $i<i_0$ and is smaller by a factor $O(L^{-2})$. Every term with $m_i-2i>e$ is smaller by a factor at most $O(t\,L^{2(i-i_0)})$ when $i>i_0$ and $O(t)$ otherwise, since $L=\log(1/t)$ grows slower than any power of $1/t$. Hence the sum equals $c_{i_0}t^e(L^2/4)^{i_0}(1+o(1))\ne0$ for small $t$, a contradiction.
\end{proof}

\begin{proof}[Proof of \cref{cor:consequences}]
(1) is a restatement of \cref{thm:main}.

(2) Since $b(n)\ge1$, the radius of convergence is at most $1$, and $b(n)\le e^{\sqrt n\log n}$ for large $n$ gives at least $1$. Rational and algebraic series are D-finite, so $B$ is neither by \cref{thm:dfinite}.

(3) The lines through at least two points of a finite set of $n$ real points, not all collinear, form a linear space whose histogram is that of the configuration. A collinear set has the single histogram $t_n=1$. So the number of real histograms is at most $b(n)+1$, and the bound follows from \cref{thm:upper}.
\end{proof}

\section{Exact values and numerical comparison}\label{sec:values}

For a graph $G$ on the vertex set $\{1,\dots,n\}$ let $\cH(G)$ be the set of histograms $(t_3,\dots,t_n)$ of families of cliques of $G$ of size at least $3$ that pairwise share no edge. Then $b(n)=|\cH(K_n)|$.

\begin{proposition}\label{prop:recurrence}
$\cH(G)=\{0\}$ if $G$ has no edges. Otherwise fix any edge $e$ of $G$. Then
\[
\cH(G)=\cH(G-e)\;\cup\bigcup_{\substack{A\text{ clique of }G,\ e\subseteq A\\|A|\ge3}}\bigl(\cH(G-E(A))+\mathbf e_{|A|}\bigr),
\]
where $\mathbf e_k$ is the $k$-th unit vector and $G-E(A)$ deletes the edges inside $A$.
\end{proposition}

\begin{proof}
A family of edge-disjoint cliques either contains no clique through $e$, and then it is a family in $G-e$, or it contains exactly one clique $A\supseteq e$, since two such cliques would share $e$. The remaining cliques are edge-disjoint from $A$, so they form a family in $G-E(A)$. Conversely, each family of either form is admissible. The union is a union of sets of histograms, so a histogram realised by several families is counted once.
\end{proof}

Each recursive call removes at least one edge, so the recursion terminates. The program \code{linear_space_histograms.py} (Python~3, standard library only) implements it with memoisation on the edge set and gives \cref{tab:values}. For $n=3,4,5$ the values agree with direct inspection: the histograms $(t_3,t_4,t_5)$ are $(0,0,0)$ and $(1,0,0)$ for $n=3$; additionally $(0,1,0)$ for $n=4$; and additionally $(2,0,0)$ and $(0,0,1)$ for $n=5$, where $(2,0,0)$ is two triangles sharing a point.

\begin{table}[ht]
\centering
\caption{Values of $b(n)$ computed from \cref{prop:recurrence}.}
\label{tab:values}
\begin{tabular}{lrrrrrrrrr}
\toprule
$n$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9\\
\midrule
$b(n)$ & 1 & 1 & 2 & 3 & 5 & 9 & 17 & 29 & 56\\
\bottomrule
\end{tabular}
\end{table}

\begingroup\sloppy
\Cref{tab:lower} compares the exact logarithms of the two lower-bound families with the main term. For each $n$, $q$ is the least prime with $q\ge\sqrt n$, $K=\lfloor n/q\rfloor$, the affine count is $\binom{q^2+K-2}{K-2}$, and the tiered count is the product in \cref{prop:tiers} with $H_j=\lfloor q^2/(j(j+1))\rfloor$ and all tiers with $\lfloor K/j\rfloor\ge3$. The entries are $B^{\rm aff}_n$ and $B^{\rm tier}_n$ where $B_n=(\log N-\frac12\sqrt n\log n)/\sqrt n$ for the family count $N\le b(n)$, computed with log-gamma in double precision by \code{growth_constants.py}. The tiered values increase towards $S=1.7885\ldots$.
\endgroup

\begin{table}[ht]
\centering
\caption{Normalised second-order term $B_n$ of the two explicit lower-bound families.}
\label{tab:lower}
\begin{tabular}{lrrrrrrrr}
\toprule
$n$ & $10^{2}$ & $10^{3}$ & $10^{4}$ & $10^{5}$ & $10^{6}$ & $10^{8}$ & $10^{10}$ & $10^{12}$\\
\midrule
$B^{\rm aff}_n$ & 0.225 & 0.429 & 0.853 & 0.936 & 0.938 & 0.993 & 0.999 & 1.000\\
$B^{\rm tier}_n$ & 0.005 & 0.487 & 1.211 & 1.470 & 1.572 & 1.732 & 1.772 & 1.784\\
\bottomrule
\end{tabular}
\end{table}

\Cref{tab:rankin} gives the exact minimum over $s$ of the Rankin bound of \cref{lem:rankin} for the small part, written as $(\text{bound}-\frac12\sqrt n\log n)/\sqrt n$. It approaches $3$ from below, as in \cref{prop:small}.

\begin{table}[ht]
\centering
\caption{Normalised minimal Rankin bound for the small part.}
\label{tab:rankin}
\begin{tabular}{lrrr}
\toprule
$n$ & $10^{4}$ & $10^{6}$ & $10^{8}$\\
\midrule
$(\text{bound}-\frac12\sqrt n\log n)/\sqrt n$ & 2.760 & 2.964 & 2.995\\
\bottomrule
\end{tabular}
\end{table}

The constants $S$, $\Xi$ and the exact counts are computed in the same program. For $S$: $S\in[1.7885296,\,1.7885306]$ from the partial sum of $2\cdot10^7$ terms and the integral tail bound used in \cref{thm:lower}. This is a numerical evaluation; \cref{thm:main} uses only $S>1.788$.

\Cref{tab:paths} gives the exact number $N_{\rm path}(n)$ of non-negative integer sequences $u_1\ge u_2\ge\dots$ with $u_j\le\lfloor n/j\rfloor$, computed by dynamic programming over $j$ with prefix sums. By \cref{prop:hyperbola} the number of large parts is at most $N_{\rm path}(n)\le e^{2\pi\sqrt n}$, and the table shows $\log N_{\rm path}(n)/\sqrt n$ increasing towards $2\pi=6.2832$.

\begin{table}[ht]
\centering
\caption{$\log N_{\rm path}(n)/\sqrt n$ against the bound $2\pi=6.2832$.}
\label{tab:paths}
\begin{tabular}{lrrrrr}
\toprule
$n$ & 100 & 400 & 1600 & 6400 & 25600\\
\midrule
$\log N_{\rm path}(n)/\sqrt n$ & 3.926 & 4.648 & 5.176 & 5.545 & 5.797\\
\bottomrule
\end{tabular}
\end{table}

\Cref{tab:coupled} gives the exact number $N_{\rm AB}(n)$ of nonincreasing integer sequences $e_1\ge e_2\ge\dots\ge1$ of any length that satisfy both (A) and (B) of \cref{prop:large}, again by dynamic programming. By \cref{prop:large} this number is at most $n\,e^{\Xi\sqrt n+2}$, and the large part is injected into this set. The ratios are far below $\Xi=4.8587$ and increase slowly with $n$.

\begin{table}[ht]
\centering
\caption{$\log N_{\rm AB}(n)/\sqrt n$ against the bound $\Xi=4.8587$.}
\label{tab:coupled}
\begin{tabular}{lrrrr}
\toprule
$n$ & 100 & 225 & 400 & 625\\
\midrule
$\log N_{\rm AB}(n)/\sqrt n$ & 1.336 & 1.587 & 1.731 & 1.820\\
\bottomrule
\end{tabular}
\end{table}

\section{Discussion}\label{sec:discussion}

\paragraph{What the proofs give.} The main term $\frac12\sqrt n\log n$ comes from block sizes $k\le\sqrt n$: the pair budget of \cref{lem:budget} confines the small part to a simplex of dimension about $\sqrt n$ whose lattice points are counted by its volume up to $e^{O(\sqrt n)}$, and the affine construction attains the same count up to $e^{O(\sqrt n)}$. Block sizes above $\sqrt n$ are cut off by \cref{lem:large}: at most $n/j$ blocks have size at least $\sqrt n+j$, which contributes only $O(\sqrt n)$ to the logarithm.

\paragraph{The constant gap.} The second-order constant lies in $[1.788,\,7.86]$. The upper constant has two parts: $3$ from the small part, which equals the volume bound, and $\Xi=4.8587$ from the large part, obtained from the hyperbola bound together with the Bonferroni bound on total size. The lower constant $S$ is the entropy of the region $\sum_kt_k/\lfloor K/k\rfloor\le q^2$ that \cref{prop:tiers} packs, namely $S=1+\sum_j\omega_j\log j$. The full simplex $\sum_kkt_k\le q^2K$ has the larger entropy constant $2$, but its typical points cannot be packed into $q^2$ lines of capacity $K$: they contain about $q^2\log2$ blocks of size above $K/2$, each of which needs its own line and leaves a gap that the remaining blocks cannot fill. Hence the constant $2$ is not reachable by packing into lines of one affine plane with one column set, and $S$ is the value of the tiered packing, whose loss against $2$ comes entirely from block sizes above $K/L$ with $L$ large. A better lower constant needs either a packing that mixes tiers on a line with a proof of its count, or hosts of a different type.

\paragraph{Real configurations.} \Cref{cor:consequences}(3) transfers the upper bound to real point--line configurations. The lower bound does not transfer: the affine blocks live over $\F_q$, and \cref{prop:tiers} gives no realisation.

\paragraph{Further questions.} Does $\bigl(\log b(n)-\frac12\sqrt n\log n\bigr)/\sqrt n$ converge, and to what? Is $b(n)$ eventually increasing at a regular rate, for example is $\log b(n+1)-\log b(n)\sim\frac{\log n}{4\sqrt n}$? \Cref{lem:monotone} gives only $b(n)\le b(n+1)$. Is the generating function $B(z)$ differentially algebraic?

\section{Conclusion}\label{sec:conclusion}

We showed that $\log b(n)=\frac12\sqrt n\log n+\Theta(\sqrt n)$ with explicit constants $1.788<\liminf\le\limsup<7.86$ for the second-order term, that the generating function of $b(n)$ is not D-finite, and we gave the complete recurrence and the exact values for $n\le9$.

\paragraph{Data and code availability.}
The source code is available at \url{https://github.com/marik-11/linear_space_histograms}.


\begin{thebibliography}{99}

\bibitem[Baker et al.(2001)]{BHP}
R.~C.~Baker, G.~Harman and J.~Pintz, The difference between consecutive primes, II, \emph{Proc. London Math. Soc.} \textbf{83} (2001), 532--562.

\bibitem[de Bruijn and Erd\H{o}s(1948)]{dBE48}
N.~G.~de Bruijn and P.~Erd\H{o}s, On a combinatorial problem, \emph{Indag. Math.} \textbf{10} (1948), 421--423.

\bibitem[Stanley(1999)]{Stanley}
R.~P.~Stanley, \emph{Enumerative combinatorics, Vol.~2}, Cambridge University Press, 1999.

\end{thebibliography}
\end{document}